\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.6cm,centering,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\U}{\mathcal U}
\newcommand{\F}{\mathcal F}

\hypersetup{pdfauthor={Ziming Wang},pdftitle={Prescribed porous scales and the fractal uncertainty principle}}
\title{\bfseries Prescribed porous scales and the\\fractal uncertainty principle}
\begin{document}
\maketitle
\vspace{-1.2em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
We characterize the pairs of global dyadic porosity requirements
that force power decay in the fractal uncertainty principle.
Read the physical and frequency scales in reciprocal order.
Count positions marked on both sides, then delete them and
the unmarked positions and count changes of label. Uniform power
decay holds exactly when the sum of the two counts has positive
lower density. The sufficient condition follows by counting
the windows in an estimate of Peng, Tang and Zheng. For every
prescribed pattern we obtain a lower bound by constructing two
sets with complementary binary digits and estimating the cost
of cancelling the Fourier phase between different digits.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}\label{result}
\subsection{Background and motivation}
Consider two sets on which an input and its Fourier transform are
to concentrate. Suppose that each set has holes on half the available
scales. We can prescribe the physical scales in the first half of a list
and the reciprocal frequency scales in the second half, or alternate
between the two sides. Both arrangements prescribe the same number of
scales on each side. We will show that the alternating pattern
forces power decay, whereas the first pattern permits a uniform
positive lower bound for the norm.

Bourgain and Dyatlov \cite[Theorem~4]{BD} proved a fractal uncertainty
principle for regular sets on the line. Cohen \cite{C} treated
ball and line porosity in higher dimensions. For overlapping
reciprocal ranges in dimension one, see also Dyatlov, Jin and
Nonnenmacher \cite{DJN}. Badalucco and Franchi
\cite[Lemma~2.1 and Remark~2.6]{BF} derived a continuation estimate
at a single scale and explained how to use separated scales.
For arbitrary global scale sets, Peng, Tang and Zheng
\cite[Theorem~1.1]{PTZ} identified the exact density threshold.
If only lower bounds $a,b$ on the two densities are given, the
condition for uniform power decay is $a+b>1$.

We prescribe the two sets of scales before taking the supremum
over geometric sets. When $a+b\le1$, a single counterexample for
those densities need not meet these prescriptions. The lower bound
below handles each pair of index sets, including patterns with
many isolated scales. Our construction uses free binary digits on
both sides. Earlier digit constructions include the discrete
Cantor sets of Dyatlov and Jin \cite{DJ} and the examples for the
Walsh--Fourier transform of Demeter \cite{D}. For the ordinary
Fourier kernel each digit interacts with digits in other positions.
The cost of these interactions will be bounded by the number
of changes of label.

\subsection{Main results}
Fix $d\ge1$ and $0<\nu<1/4$. We use the Fourier transform
$$
     \F f(\xi)=\int_{\R^d} f(x)e^{-2\pi i x\cdot\xi}\dd x .
$$
A set is $\nu$-porous on balls at diameter $T$ if every open
ball of diameter $T$ contains an open ball of radius $\nu T$
disjoint from the set. For porosity on lines we also require
that the center of this hole can be chosen on any prescribed
diameter of the original ball. The location of the hole may depend on the
chosen direction.

Let $N\ge1$ and $A,B\subset\{0,\ldots,N-1\}$. A pair of
measurable sets $X,Y\subset\R^d$ is admissible if
\begin{equation}\label{hyp}
 \begin{aligned}
 i\in A&\ \Longrightarrow\ X\text{ is $\nu$-porous on balls at diameter }2^{-i-1},\\
 j\in B&\ \Longrightarrow\ Y\text{ is $\nu$-porous on lines at diameter }2^j.
 \end{aligned}
\end{equation}
We require the same scales at every location. Other scales may also be porous. Define
$$
  \U_N(A,B)=\sup_{X,Y}\|\one_X\F^{-1}\one_Y\|_{L^2(\R^d)\to L^2(\R^d)}
$$
over all admissible pairs. We always have $\U_N(A,B)\le1$.

Read the elements of the symmetric difference $A\mathbin\triangle B$
in increasing order, writing $a$ for membership in $A$ and $b$ for
membership in $B$. Let $s$ be the number of adjacent unequal
letters in this word, with $s=0$ for words of length at most one.
Set
\begin{equation}\label{count}
       m=|A\cap B|,\quad D(A,B)=m+s.
\end{equation}

\begin{theorem}\label{main}
There are $c,C>0$ depending only on $d,\nu$ such that
\begin{equation}\label{low}
                \U_N(A,B)\ge c\exp(-C D(A,B)).
\end{equation}
The lower bound holds even for compact $X\subset[0,1]^d$ and
$Y\subset[0,2^N]^d$ with line porosity on both sides.
For every $\eta>0$ there are $C_\eta,\beta_\eta>0$ depending
only on $d,\nu,\eta$ such that
\begin{equation}\label{up}
      D(A,B)\ge\eta N\quad\Longrightarrow\quad
      \U_N(A,B)\le C_\eta 2^{-\beta_\eta N}.
\end{equation}
Consequently, for any sequence $(A_N,B_N)$ the following are equivalent.
\begin{enumerate}
\item There are $C_0,\beta>0$ with
$\U_N(A_N,B_N)\le C_0 2^{-\beta N}$ for all $N$.
\item $\displaystyle\liminf_{N\to\infty}D(A_N,B_N)/N>0$.
\end{enumerate}
\end{theorem}

For instance, when $N$ is even, prescribing the even positions
on one side and the odd positions on the other gives $D=N-1$.
Prescribing the first half on one side and the second half on the
other gives $D=1$. In the latter case the norms can stay bounded
below by a positive constant. Both examples have the same two
densities and no common indices. Even a combined density below
one can suffice, as when the two prescribed sets are the classes
zero and one modulo four.

The theorem concerns the supremum over admissible sets. It does
not determine the optimal decay exponent or the norm of a given
pair of sets.

\subsection{Organization}
Section~\ref{upper} reduces the sufficient condition to the finite
window estimate of Peng, Tang and Zheng. Section~\ref{cont} gives
the analytic details of that estimate in the form we use.
Sections~\ref{boxes} and \ref{phase} give the lower bound.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item $B(x,r)$ denotes an open Euclidean ball of radius $r$.
We use $|E|$ for Lebesgue measure or the cardinality of a finite set.
\item For a function $u$ we write $\widehat u=\F u$ and
$\|u\|_E=\|\one_Eu\|_2$. We write $S(a)=\{\xi:\operatorname{dist}(\xi,S)\le a\}$.
\item We write $X_1\lesssim X_2$ for $X_1\le C X_2$ with a constant
depending only on $d,\nu$, unless other parameters are specified.
The constants may change at each occurrence.
\end{itemize}

\section{Counting in a fixed window}\label{upper}
\subsection{The analytic input}
For positive integers $K,L$ define
$$
       H_L=\#\{i\in A:|B\cap(i,i+L]|\ge K\}.
$$
The estimate \cite[(5.2)]{PTZ} provides an integer $K$ depending
only on $d,\nu$ and, for each $L$, a number $q_L\in(0,1)$ depending
only on $d,\nu,L$ such that
\begin{equation}\label{window}
                 \U_N(A,B)\le q_L^{H_L/2}.
\end{equation}
In particular a frequency index may be used at several physical
indices. This follows from the iteration of weighted estimates
for a single function in \cite[Proposition~4.1]{PTZ}.

We include the argument leading to \eqref{window} in Section~\ref{cont},
so the dependence on the arrangement of scales is explicit.

\subsection{From switches to windows}
\begin{lemma}\label{comparison}
For all positive integers $K,L$ and $D=D(A,B)$ one has
\begin{equation}\label{both}
 \frac{D-1}{3}-(K+1)\left\lceil\frac NL\right\rceil
                       \le H_L\le (L+1)D.
\end{equation}
\end{lemma}
\begin{proof}
Each of the $m$ common positions gives a singleton interval.
Another family of intervals comes from adjacent letters $ab$ in
the word of single labels. Use the two original indices as
endpoints. This second family contains at least $(s-1)/2$
intervals, since changes alternate in orientation. Within each
family the closed intervals are disjoint. Choose the larger
family. It gives at least $(D-1)/3$ disjoint intervals with
left endpoints in $A$ and right endpoints in $B$.

Divide the index set into consecutive blocks of length $L$,
allowing a shorter last block. In each block at most one of the
chosen intervals starting there can end outside. Discard it if
present. Of the remaining intervals in the block, all but the
last $K$ have at least $K$ later right endpoints in the same
block. This proves the first inequality.

For each index $i$ counted by $H_L$ choose $j\in B\cap(i,i+L]$.
Charge $i$ to a common position in $[i,j]$ if there is one.
Otherwise the single labels at the endpoints differ. Charge $i$
to the left position of a change of label within $[i,j]$.
Each of the $D$ possible positions receives at most $L+1$ charges.
\end{proof}

For $0<\eta\le1$ take $L=\lceil 12(K+1)/\eta\rceil$ with $K$
as in \eqref{window}. If $D\ge\eta N$ and $N\ge12(K+2)/\eta$,
then \eqref{both} gives $H_L\ge\eta N/6$. This proves \eqref{up}
by \eqref{window}, increasing $C_\eta$ for the remaining $N$.
For $D=o(N)$ every fixed window detects only $o(N)$ positions.
A lower bound for the norm is still needed in this case.

\section{The finite window estimate}\label{cont}

We give the argument for \eqref{window} to specify exactly how the
same frequency scale can enter several contractions. The local
estimate and the weight below are due to Badalucco and Franchi
\cite{BF}. The selection of the frequency scales and the iteration
for a fixed input follow Peng, Tang and Zheng
\cite[Sections~2--5]{PTZ}.

\subsection{Sampling on a thick set}

We recall the interval case of the quantitative Logvinenko--Sereda
inequality \cite{Kov}. If $E\subset\R$ is measurable and
$|E\cap I|\ge\gamma l$ on every interval $I$ of length $l$, then
$$
 \|u\|_2\le\exp(C_\gamma(1+l\lambda))\|u\|_E
$$
whenever $\widehat u$ is supported in an interval of length $\lambda$.
Here $0<\gamma\le1$. We give a short proof for this normalization.

Modulation centers the frequency interval at zero. On an interval $I$
of length $l$, every polynomial $P$ of degree less than $n$ satisfies
$$
 \|P\|_I\le (C/\gamma)^n\|P\|_{E\cap I}
$$
for an absolute $C$. Indeed, on a set of measure at least
$\gamma l/2$ in $E\cap I$ its modulus is at most
$(2/(\gamma l))^{1/2}\|P\|_{E\cap I}$. Choose $n$ points there
separated by $\gamma l/(4n)$ by discarding an interval of radius
$\gamma l/(4n)$ at each choice. Order the points from left to right.
For the $j$th Lagrange basis polynomial, $0\le j<n$, the denominator
has modulus at least
$(\gamma l/(4n))^{n-1}j!(n-1-j)!$ and the numerator is at most
$l^{n-1}$ on $I$. Summing these bounds and using
$n!\ge(n/e)^n$ gives the assertion.

Partition the line into intervals of length $l$. On each interval
approximate $u$ by the Taylor polynomial of order $n-1$ at the
left endpoint. The compact Fourier support gives a smooth representative.
By the integral remainder and Young's inequality on each interval,
the error in $\|\cdot\|_I$ is at most
$l^n\|u^{(n)}\|_I/n!$. The polynomial estimate and the triangle
inequality in the square sum over intervals give
$$
 \|u\|_2\le(C/\gamma)^n\|u\|_E+
 2(C/\gamma)^n\frac{(\pi l\lambda)^n}{n!}\|u\|_2 .
$$
Taking $n=\lceil C'(1+l\lambda)/\gamma\rceil$ with $C'$ sufficiently
large absorbs the last term.

\subsection{Continuation at one scale}

Suppose $S$ is $\nu$-porous on lines at diameter $l\ge4/\nu$,
$\operatorname{supp}\widehat g\subset S(1)$ and $g\in L^2(\R^d)$.
There are $0<\delta<1/16$ and $C,c,H>0$ depending only on $d,\nu$
such that, for $\rho l\ge H$,
\begin{equation}\label{growth}
 \|g\|_{B(y,(1+\delta/2)\rho)}
 \le e^{C\rho l}\|g\|_{B(y,\rho)}+e^{-c\rho l}\|g\|_2 .
\end{equation}
We follow the cap argument of \cite[Lemmas~2.1--2.4]{BF}.
Translate $y$ to zero and write $B_0=B(0,\rho)$. For a unit vector
$\theta$, set $z=\rho\theta/2$, $b=(1/2+2\delta)\rho$,
$b'=(1/2+\delta)\rho$ and
$$
 E=B(z,b)\setminus B_0,\quad E'=B(z,b')\setminus B_0.
$$
Expanding the squared distance to $z$ shows that
$(1-2\delta-4\delta^2)\rho<x\cdot\theta<(1+2\delta)\rho$
on $E$. The set $\Omega=\R^d\setminus S(\nu l/2)$
meets each segment of length $l$ in length at least $\nu l/4$.
Indeed, use the prescribed diameter to find the center of a hole and
intersect the concentric ball of radius $\nu l/4$ with the segment.
If $h$ is supported in $E$, Fourier transformation in $\theta^\perp$
leaves its support in the $\theta$ coordinate in an interval of
length $5\delta\rho$. Applying the preceding sampling inequality to
the Fourier transform in that coordinate, and integrating in the
others, gives
$$
 \|h\|_2\le e^{C_\nu(1+\delta\rho l)}\|\widehat h\|_\Omega .
$$

Choose a nonnegative Schwartz function $\psi$ with Fourier support in
$B(0,1)$, positive minimum on the closed unit ball and
$(1+|x|^2)\psi(x)\le1$. One can take the squared modulus of the
inverse transform of a smooth nonnegative bump of small support
about zero and then decrease its amplitude. With $T_n$ the Chebyshev
polynomial of degree $n=\lfloor\nu\rho l/8\rfloor$, set
$$
 w(z+bx)=T_n(1+(1-|x|^2)\psi(x)).
$$
Then $|w|\le1$ outside $B(z,b)$, $\|w\|_\infty\le4^n$, and on
$B(z,b')$ we have $w\ge e^{c_d n\sqrt\delta}/2$. Indeed there
$1-|x|^2\ge1-(b'/b)^2\gtrsim\delta$, and
$T_n(\cosh u)=\cosh(nu)$. The transform of $w$ is a finite
measure supported in the closed ball of radius $n/b$ about zero,
by expanding the polynomial. Thus $\widehat{wg}$ vanishes on
$\Omega$ since $1+n/b\le\nu l/2$.

Apply the slab estimate to $h=\one_E wg$. On $\Omega$ its Fourier
transform is the negative of the transform of $\one_{E^c}wg$.
Plancherel gives
$$
 \|g\|_{E'}\le
 2\exp(C_\nu(1+\delta\rho l)-c_d n\sqrt\delta)
 (4^n\|g\|_{B_0}+\|g\|_2).
$$
For large $\rho l$ we have $n\ge\nu\rho l/16$.
Choose $\delta$ so small that $C_\nu\delta<c_d\nu\sqrt\delta/32$.
Finitely many of the sets $E'$ cover the shell from radius $\rho$
to $(1+\delta/2)\rho$. Indeed on the central ray the distance
to $z$ is at most $(1/2+\delta/2)\rho$ throughout this shell,
and a finite $\delta/2$-net of directions suffices. Increasing $H$
absorbs the covering constant in the exponential error and proves
\eqref{growth}.

\subsection{A sequence of scales and the distance weight}

Let $Q_k=k+[-1/2,1/2)^d$ for $k\in\Z^d$ and suppose
$U_k=B(y_k,r)\subset Q_k$, with $r=\nu/4$. Set
$\rho_j=(1+\sqrt d)(1+\delta/2)^{-j}$ and choose $J$ least with
$\rho_J\le r$. Given $0<\zeta<1$, choose $m_0$ large enough that
$$
 D_0=2^{m_0}/(1+\delta/2)>1,\quad C/(D_0-1)\le c/2,\quad
 2^{m_0}\ge 4/\nu,\quad
 \rho_1 2^{m_0}\ge\max\{H,2c^{-1}\log(J/\zeta)\}.
$$
Suppose $S$ is line porous with constant $\nu$ at $J$ diameters
$2^{u_j}$ with $m_0\le u_1$ and $u_{j+1}\ge u_j+m_0$.
Write $a_j=\rho_j2^{u_j}$ and $W=\sum_{j=1}^J a_j$.
The ratio of consecutive $a_j$ is at least $D_0$.
Apply \eqref{growth} with center $y_k$ from the largest physical
ball to the smallest. The $j$th error coefficient is at most
$\exp(C\sum_{i<j}a_i-ca_j)\le\exp(-ca_j/2)\le\zeta/J$.
Since $Q_k\subset B(y_k,\rho_0)$, this gives
$$
 \|g\|_{Q_k}\le e^{CW}\|g\|_{U_k}+\zeta\|g\|_2
 \quad\text{if }\operatorname{supp}\widehat g\subset S(1).
$$

For nonempty $F\subset\R^d$ set $w(x)=(1+\operatorname{dist}(x,F))^{-1}$
and $w_k=\sup_{Q_k}w$. Fix a Schwartz function $\varphi$ of Fourier
support in $B(0,1/2)$ with $|\varphi|\ge1$ on $Q_0$, obtained from
a sufficiently narrow bump. With $\varphi_k(x)=\varphi(x-k)$,
$$
 \sum_k w_k |\varphi_k(x)|^2\le C_\varphi^2 w(x).
$$
This follows from $w_k/w(x)\le1+\sqrt d+|x-k|$ and rapid decay.
Fix $\zeta=1/(2C_\varphi)$ with $C_\varphi\ge1$. If $\widehat u$
vanishes almost everywhere off $S$, apply the preceding estimate
to $g=\varphi_k u$. The Fourier support is contained in $S(1)$
by convolution, even for a nonclosed $S$. Multiply by $\sqrt{w_k}$
and take the square sum. For $U=\bigcup_k U_k$ we get
$$
 \|\sqrt w u\|_2\le C_\varphi e^{CW}\|\sqrt w u\|_U+
 \tfrac12\|\sqrt w u\|_2 .
$$
The global error is thus absorbed after summation.

\subsection{Contraction at a counted position}

Let $\widehat f$ vanish almost everywhere off $Y$ and take $X$
nonempty. Set
$$
 M(t)=\int_{\R^d}\frac{|f(x)|^2}{1+\operatorname{dist}(x,X)/t}\dd x.
$$
Use $K=Jm_0$ in the definition of $H_L$. For each index $i$ counted
there, take every $m_0$th element of $B\cap(i,i+L]$, stopping
at the $K$th element. Their differences $u_j$ from $i$ satisfy
the separation conditions above and $u_J\le L$.

Take $t=2^{-i}$, $F=t^{-1}X$, $S=tY$ and $u(x)=t^{d/2}f(tx)$.
Then $\widehat u$ is supported in the required sense on $S$, which
is line porous at each diameter $2^{u_j}$. The ball $B(tk,t/4)$
contains a hole of radius $\nu t/2=2rt$ disjoint from $X$. Halving
its radius and dividing by $t$ gives a ball $U_k$ as above whose
points are at distance at least $r$ from $F$. Since $W\le J\rho_0 2^L$,
we conclude that
$$
 \int_{\operatorname{dist}(x,X)\ge rt}
 \frac{|f(x)|^2}{1+\operatorname{dist}(x,X)/t}\dd x
 \ge \frac{e^{-2CJ\rho_0 2^L}}{4C_\varphi^2} M(t).
$$
For $s\ge r$ the decrease of the weight from $(1+s)^{-1}$ to
$(1+2s)^{-1}$ is at least $r/(1+2r)$ times the former weight.
Thus $M(t/2)\le q_L M(t)$ at each counted position, with
$q_L=1-r e^{-2CJ\rho_0 2^L}/((1+2r)4C_\varphi^2)<1$.
At every other position monotonicity suffices. Consequently
$$
 \|\one_X f\|_2^2\le M(2^{-N})\le q_L^{H_L} M(1)
 \le q_L^{H_L}\|f\|_2^2 .
$$
All these inequalities apply to one fixed input, so the same
frequency index can be used in different windows. This proves
\eqref{window}.

\section{A construction with complementary digits}\label{boxes}
\subsection{Free and fixed positions}
We now construct the sets for the lower bound without any
assumption on the number of windows. We keep a digit free on at
most one side at a time and leave a margin around each prescribed
hole scale. The total number of positions lost to these margins
will be controlled by $D(A,B)$.

Choose an integer $R\ge2$ and $0<\eps<1$ depending only on
$d,\nu$ such that
\begin{equation}\label{gap}
                 \sqrt d(2^{-R}+\eps)<1/2-2\nu .
\end{equation}
Extend the word of single labels to a coloring of all $N$ positions.
At any unassigned position use the most recent single label,
using the first single label before the word starts. If the word
is empty, use $a$ everywhere. The full coloring has exactly $s$
changes. Define
$$
 \begin{aligned}
 I_X&=\{i:\text{color }b,\ \operatorname{dist}(i,A)>R\},\\
 I_Y&=\{j:\text{color }a,\ \operatorname{dist}(j,B)>R\},
 \end{aligned}
$$
where the distance to the empty set is infinite. These two
sets are disjoint, and
\begin{equation}\label{lost}
        N-|I_X|-|I_Y|\le(2R+1)m+2Rs .
\end{equation}
Indeed the $R$-neighborhoods of common positions account for at
most $(2R+1)m$ missing positions. Every other missing position
lies within distance $R$ of a single label of the opposite color.
Each cut between distinct colors accounts for at most $R$ such
positions on either side.

In one coordinate take the finite sets
$$
 \begin{aligned}
  X_0&=\left\{\sum_{i\in I_X} x_i2^{-i-1}: x_i\in\{0,1\}\right\},\\
  Y_0&=\left\{\sum_{j\in I_Y} y_j2^j: y_j\in\{0,1\}\right\}.
 \end{aligned}
$$
Use the Cartesian products
\begin{equation}\label{sets}
 X=(X_0+[0,\eps 2^{-N}])^d,\quad
 Y=(Y_0+[0,\eps])^d .
\end{equation}
They lie in the prescribed boxes. The intervals in each coordinate
are disjoint, since distinct left endpoints differ by at least
$2^{-N}$ and $1$, respectively. Thus
\begin{equation}\label{volume}
               \sqrt{|X||Y|}=\eps^d 2^{-d(N-|I_X|-|I_Y|)/2}.
\end{equation}

\subsection{Holes in every direction}
\begin{lemma}\label{porous}
The sets \eqref{sets} have line porosity at every diameter
specified for them in \eqref{hyp}.
\end{lemma}
\begin{proof}
Take $i\in A$ and $T=2^{-i-1}$. In each coordinate the free
positions before $i$ give multiples of $2^{R+1}T$, and the
positions after $i$ give a sum of size at most $2^{-R}T$.
The added interval has length at most $\eps T$. For $j\in B$
and $T=2^j$ the same statements hold for $Y$ with the roles of
earlier and later positions interchanged. By \eqref{gap} each
set at the indicated scale lies in a union of balls with centers
in $(2^{R+1}T)\Z^d$ and radii less than $(1/2-2\nu)T$.

A test ball of diameter $T$ meets at most one of these balls.
We use the two choices of center in \cite[Section~6]{PTZ}.
If it meets none the assertion follows at once. Otherwise let
$z$ be the center of the ball it meets, $x$ the test center and
$v$ any unit vector. At least one of
$x\pm(1/2-\nu)Tv$ has distance at least $(1/2-\nu)T$ from $z$,
by averaging squared distances. The open ball of radius $\nu T$
about this point lies inside the test ball and misses the set.
\end{proof}

\section{The cost of removing the phase}\label{phase}
\subsection{A separated expansion}
Consider the operator $T:L^2(Y)\to L^2(X)$ with kernel
$e^{2\pi i x\cdot\xi}$. A pointwise bound for the oscillation
of this kernel would be insufficient when $s$ is large. We use
a sum of products of functions of $x$ and $\xi$ instead.

\begin{lemma}\label{expand}
Suppose sets $X,Y$ have finite measure and on $X\times Y$ we have
\begin{equation}\label{decomp}
      x\cdot\xi=\sum_{\ell=1}^n c_\ell a_\ell(x)b_\ell(\xi)
                    \pmod{\Z},\quad
      \|a_\ell\|_\infty,\|b_\ell\|_\infty\le1
\end{equation}
with measurable factors. Then
$$
             \|T\|\ge \sqrt{|X||Y|}
                 \exp\left(-2\pi\sum_{\ell=1}^n |c_\ell|\right).
$$
\end{lemma}
\begin{proof}
Expand the exponential of $-2\pi i$ times the sum in
\eqref{decomp}. For degree $k$ the absolute sum of the coefficients
is at most $(2\pi\sum_\ell|c_\ell|)^k/k!$, and every term
has factors of modulus at most one. Multiplication of the kernel
of $T$ by such a product amounts to composing $T$ with two
multiplication operators of norm at most one. The series converges
absolutely in operator norm, and uniform convergence of the kernels
identifies the sum with the operator of constant kernel one.
Its norm is $\sqrt{|X||Y|}$, proving the inequality.
\end{proof}

\subsection{The digit interactions}
\begin{proof}[Proof of the lower bound in Theorem~\ref{main}]
For the sets \eqref{sets}, the digits and interval remainders are
measurable functions of their own variables by disjointness.
In each coordinate, multiplying the two digit sums gives terms
$x_i y_j 2^{j-i-1}$. The terms with $j>i$ are integers, and
$j=i$ is excluded by $I_X\cap I_Y=\varnothing$. For $j<i$ the
two positions have different colors. They straddle some cut
between $h$ and $h+1$ at which the color changes. For any one cut
$$
      \sum_{j\le h<i}2^{j-i-1}
      =\left(\sum_{j=-\infty}^h 2^j\right)
       \left(\sum_{i=h+1}^{\infty}2^{-i-1}\right)=1 .
$$
Counting a pair at every cut it crosses can only enlarge the
sum. The total cost of the digit terms in one coordinate is at most $s$.

Write $x=x^0+x'$ and $\xi=\xi^0+\xi'$ for the digit parts and
the remainders. The other terms are $x'\cdot\xi+x^0\cdot\xi'$.
In each coordinate the products of the two suprema are bounded
by $\eps 2^{-N}2^N$ and $\eps$, respectively. After normalizing
the factors we obtain \eqref{decomp} with
$\sum_\ell |c_\ell|\le d(s+2\eps)$. Lemma~\ref{expand} and
\eqref{volume} give
$$
 \U_N(A,B)\ge\|T\|\ge
       \eps^d 2^{-d(N-|I_X|-|I_Y|)/2}e^{-2\pi d(s+2\eps)}.
$$
By \eqref{lost} this proves \eqref{low}, for example with
$
 c=\eps^d e^{-4\pi d\eps},\quad
 C=d((2R+1)\log(2)/2+2\pi).
$ The frequency set is
a finite union of boxes with boundary of measure zero.
By density in $L^2(Y)$ one can retain half the bound with a
smooth Fourier transform compactly supported in the interior
of $Y$, hence with a Schwartz function in the physical variable.
\end{proof}

If $D(A_N,B_N)/N$ tends to zero along some subsequence, then
\eqref{low} rules out every uniform estimate in part (i) of
Theorem~\ref{main}. A positive lower limit gives \eqref{up}
for all sufficiently large $N$ with a fixed $\eta>0$, completing
the proof.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}